\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,tikz}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\E}{\mathcal E}\newcommand{\Oset}{\mathcal O}
\newcommand{\pii}{\operatorname{par}}
\newcommand{\xor}{\mathbin\oplus}
\title{Sharp parity-resource bounds and Sun-tree realizations\\[3pt]\large Nonnegative Boolean pair costs at treewidth two}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{Manuscript, edition 3, 22 October 2026\\[-2pt]\small DOI: \href{https://doi.org/10.5281/zenodo.23565586}{10.5281/zenodo.23565586}}
\begin{document}\maketitle
\begin{abstract}
A Boolean network with nonnegative unary and pair costs defines a boundary
response by minimizing its hidden variables. At ordinary treewidth two,
we determine the least resources permitting a strict global parity gap on
$n\ge3$ boundary bits: $4n-9$ hidden variables and $9n-18$ genuine pair
scopes, minimized separately. Every scope-optimal graph, after hidden
isolates are removed, is a tree of $n-2$ three-hidden Sun graphs.
The proof removes a boundary cherry and its next triangle, saving four
hidden variables and nine scopes. We then characterize responses whose even-parity values are all equal
on each such tree. Exact minimum identities across its cuts determine
compatibility; a sum of budgets determined by four odd residuals per block gives
the least absolute baseline. A single nonnegative energy identity supplies
the local budget bound, replacing a finite certificate argument. An exact
subset dynamic program optimizes the baseline over all labelled trees,
retains ties and has a separately checkable full-input certificate.
Explicit nonnegative tables attain the bounds. The structural proofs use
the stated ternary interface results from the companion compression paper;
no graph census is a premise.
\end{abstract}
\noindent\textbf{Status.} These are candidate theorems supported by written
arguments and exact diagnostic checks; they have not met AIM-R v2.5's
established-status threshold. No human mathematician has examined this work.
No proof-assistant formalization is supplied. The support record separates
proofs, finite checks and AI reviews; publication itself certifies none of them.

\section{The question and its two parts}
\subsection{From a local parity constraint to a global network}
Three boundary bits already require three hidden bits and nine interactions
to sustain six strict even-face inequalities at treewidth two
\cite[Theorem~13.1]{compression}. How does that obstruction grow when more
boundary bits are added? And, once the smallest graphs are known, which
numerical responses can those graphs actually realize?

The two questions have different quantifiers. The first minimizes resources
over \emph{some} response with a strict separation between its two parity
banks. The second fixes every response value and retains its absolute
baseline. A graph that is optimal for one parity response need not realize
an arbitrary prescribed response. Keeping that distinction explicit is
essential to both the lower-bound proof and the synthesis theorem.

Our central graph is the \emph{three-hidden Sun}, also called a literal
Sun when we mean this specified graph rather than just its response.
Its ports are $a,b,c$,
its private hidden vertices $u,v,w$, and its edges are
\begin{equation}\label{eq:sun-edges}
 uv,uw,vw,av,aw,bu,bw,cu,cv.
\end{equation}
It consists of a hidden triangle with one boundary vertex adjacent to each
edge's endpoints. A \emph{Sun tree} joins such graphs at distinct ports,
one shared Boolean port for each adjacent pair of blocks. The shared ports
are hidden in the full network. Unshared ports are the original boundaries.
The block incidence graph is a tree, and a block has at most three neighbours.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.9,every node/.style={circle,draw,inner sep=2.5pt}]
\node(u)at(0,1){$u$};\node(v)at(-1,0){$v$};\node(w)at(1,0){$w$};
\node(a)at(0,-1){$a$};\node(b)at(1.7,1){$b$};\node(c)at(-1.7,1){$c$};
\foreach \x/\y in {u/v,u/w,v/w,a/v,a/w,b/u,b/w,c/u,c/v}{\draw(\x)--(\y);}
\end{tikzpicture}\qquad
\begin{tikzpicture}[every node/.style={draw,rounded corners,inner sep=5pt}]
\node(s1)at(0,0){Sun};\node(s2)at(1.7,0){Sun};
\node(s3)at(3.4,0){Sun};\node(s4)at(5.1,0){Sun};
\draw(s1)--node[above,draw=none]{$q_1$}(s2);
\draw(s2)--node[above,draw=none]{$q_2$}(s3);
\draw(s3)--node[above,draw=none]{$q_3$}(s4);
\end{tikzpicture}
\caption{One Sun, and a four-block path represented schematically.
Each line on the right means one identified ear variable, not an extra
pair interaction. Four Suns have six unshared boundary ports, fifteen
hidden bits and thirty-six genuine scopes. A four-block star is also possible.}
\end{figure}

\subsection{Model and main conclusions}
All variables are Boolean. For $n$ distinct boundary variables $x$ and
finitely many hidden variables $y$, a presentation has energy and response
\begin{equation}\label{eq:model}
 E(x,y)=\kappa+\sum_i U_i(z_i)+\sum_{ij}T_{ij}(z_i,z_j),
 \qquad F(x)=\min_y E(x,y),\qquad z=(x,y).
\end{equation}
All primitive cells and $\kappa$ are finite nonnegative rationals. Real
extensions will be stated explicitly. We aggregate repeated pairs, reverse
arguments when necessary, turn loops into unaries, and absorb separable pair
tables into nonnegative unaries and a constant. The last operation is exact:
at a minimizing cell $(i_0,j_0)$ of a separable table with value $k$,
\[
 T(i,j)=k+[T(i,j_0)-k]+[T(i_0,j)-k].
\]
A \emph{genuine scope} is a remaining unordered pair, with nonzero mixed
difference $T(0,0)+T(1,1)-T(0,1)-T(1,0)$. Its graph has ordinary
treewidth at most two. Thus it has a tree decomposition with bags of at
most three vertices; the boundaries are not completed to a clique.
Constants and unaries are uncharged but never discarded.

Let $\pii(x)=\xor_i x_i$, and write $\E_n,\Oset_n$ for the even and odd
assignments. The strict global condition is
\begin{equation}\label{eq:global-gap}
 \max_{x\in\E_n}F(x)<\min_{x\in\Oset_n}F(x).
\end{equation}
Values inside either bank may be nonuniform. Let $h_n$ be the least hidden
count among all such presentations, without a scope cap. Let $e_n$ be the
least genuine scope count, without a hidden cap.

\begin{theorem}[Resources and equality structure]\label{thm:resources}
For every $n\ge3$,
\[
 h_n=4n-9,\qquad e_n=9n-18.
\]
Every presentation attaining the scope minimum, after hidden isolates are
minimized into its retained constant, has genuine graph a Sun tree with
$n-2$ blocks and $n-3$ distinct shared ports. All nonisolated hidden degrees
are four, all boundary degrees two, and its nonisolated hidden count is
$4n-9$. Conversely every such graph realizes
\[
 F_n(x)=3(n-2)+2\pii(x).
\]
The hidden and scope minima are separate; the graph classification is for
scope optima, not for every hidden optimum or every choice of primitive costs.
\end{theorem}

The proof occupies Sections~2--4. Its imported ternary results are identified
in Section~2; the new induction is written out. Section~5 proves the local
absolute-cost bound. Section~6 gives a necessary and sufficient cut-and-budget
criterion on any specified Sun tree. Section~7 optimizes over all labelled
trivalent trees. Its subset recurrence is a standard tree-optimization
method; the specialization here is the physical objective and feasibility
test, not the invention of dynamic programming.

For example, for $n=3,4,5,6$ the optimal $(h,e)$ pairs are
$(3,9),(7,18),(11,27),(15,36)$. Yet a six-boundary profile can be feasible
on some paths and infeasible on every branching star at a given baseline.
The example in Section~7 illustrates why knowing the resource count is not
the same as solving numerical synthesis.

\paragraph{Terminology used in the proofs.}
A \emph{bank} is one parity class of boundary assignments; a \emph{flat even bank} means that all its response values are equal. A \emph{slice} pins some original boundaries to fixed values. A \emph{source} is the response of an admissible presentation. A \emph{port} or \emph{ear} of a Sun is one of its three outer vertices; an \emph{arm} is a fragment meeting the rest only at a specified pair of central vertices. A completion \emph{page} on an edge $uv$ starts with a triangle $uvz$ and its attached interior; three one-boundary fragments meeting only at $uv$ form a \emph{book}. These words describe graph pieces, not additional hypotheses on their costs.

A \emph{copy contraction} restricts a hidden neighbour to equal or complement a retained bit and contracts their actual graph edge. A \emph{bit gauge} here is simply a complementation of Boolean coordinates, compensated when needed to preserve which parity bank is cheap. A \emph{root state} means a chosen central hidden state, not a boundary vertex. A \emph{literal Sun} and a \emph{genuine scope} have the graph meanings defined above. The four-entry local budget is the function $\phi$ of the four odd residuals in Section~\ref{sec:local}.

\subsection{Closest literature and the claimed contribution}
This is a question about graph-constrained pseudo-Boolean quadratization:
representing a function as a minimum of a quadratic function over auxiliary
Boolean variables. Quadratization and auxiliary-variable bounds, including
parity, have a substantial literature \cite{ABCG,BCRH}. Those unrestricted
representation problems do not impose our ordinary treewidth-two graph and
nonnegative absolute-cost conventions. We make no claim to introduce parity
quadratization or to improve unrestricted auxiliary-variable bounds.

Minimization on bounded-width graphical models is standard; its tropical
interpretation is classical \cite{PS}. The threshold-gluing proof below is
an instance of assembling compatible relations along a tree, related in
method to acyclic joins \cite{BFMY}. Generic optimization of a tree with
permitted splits and local tripartition weights has direct precedent in
ASTRAL \cite{ASTRAL,ASTRALII}. Binary linear independence supplies our
representative-row lemma, without an asserted new general matroid principle.

The contribution examined here is the exact parity-resource recurrence and
scope-equality graph, followed by the absolute nonnegative realization
criterion and its topology optimization. The ternary compression and Sun
optimizer theorems are credited to the companion papers \cite{compression,sun}.
Our bounded literature audit did not find an equivalent complete statement
in the inspected sources; it does not establish historical priority.

\tableofcontents
\section{The ternary interfaces and global exchange}\label{sec:interfaces}
We first specify what is imported, so that the induction has no hidden
classification or census premise. A pair $p,q$ is \emph{compatible} when
adding its edge to the genuine graph preserves treewidth at most two.
The edge may have no energetic factor. A ternary response has
\emph{strict even faces} if, on each square face of the three-cube, the sum
of its even corners is less than the sum of its odd corners.
By a \emph{cube claw} we mean one cube vertex and its three neighbours.

\begin{proposition}[The exact ternary inputs]\label{prop:inputs}
The following results hold for finite nonnegative rational presentations
of width at most two.
\begin{enumerate}
\item A ternary fragment on $a,p,q$ with compatible pair $p,q$ has an exact
one-hidden-star representation, together with a table on $pq$ and at most
one of $ap,aq$. All absolute conditional values are preserved.
\item A strict-even-face response has no compatible pair of boundaries,
and no compatible separator $\{c,u\}$, with $c$ a boundary and $u$ hidden,
separating the other two boundaries. The separator need not be minimal,
and its pair need not be energetic.
\item Three arbitrary one-boundary fragments cannot meet only on a common
compatible hidden pair and give a strict-even-face response.
\item At an all-hidden central triangle with three distinct one-boundary
arm separators, every choice of four even-row central optimizers forms a
cube claw. Arm costs may be arbitrary fragments on their prescribed
interfaces. In particular they are not assumed bare in this assertion.
\item Strict even faces require at least three hidden variables and nine
genuine scopes. At three hidden variables the genuine graph is the Sun.
\end{enumerate}
\end{proposition}
The first is \cite[Theorem~1.3(1)]{compression}. The separator and book
exclusions are \cite[Lemma~12.5]{compression}. For the book assertion,
compress each of the three fragments \emph{separately} by the first input:
the separator-only tables are owned once, and each arm is a star plus at
most one outer-to-separator direct table. Bare two-table arms are included.
This is exactly the book used in that lemma's proof. These are proof-internal inputs: for the book, see the proof of \cite[Lemma~12.5]{compression}, the paragraph beginning ``The remaining repeated-separator patterns'' and its reduction to a book. For the claw, see the proof of \cite[Lemma~12.6]{compression}, from the choice of a central optimizer at each even row through the four-point-shape exclusions ending ``Only the claw remains.'' They are not assertions contained in those lemma statements alone.

In the latter use we have precisely three star-compressed arms on three distinct central-triangle edges, each retaining its permitted direct outer-to-separator table. Exact arm replacement preserves every conditional value, and hence every original central optimizer. We do not eliminate a central triangle vertex here: the companion's preliminary low-degree elimination locates its kernel; the quoted conditional book and shape arguments are applied to our already located triangle with all three central vertices fixed. Any arm-interior elimination is performed with its separator held fixed.
The last input is \cite[Theorem~13.1 and Lemma~13.6]{compression}; the Sun
part can also be read directly from its three-hidden argument. The imported
source and exact labels are retained in the claim-to-premise map. We use
neither an arbitrary-size census nor an unproved extension of a bare-arm lemma.

Pinning any $n-3$ original boundaries in \eqref{eq:global-gap} gives a
strict ternary response. An odd pin changes which bank is cheap; complement
one retained bit to restore the even-cheap convention. In the cross-pin
comparison of Section~\ref{sec:synchronization}, choose this bit in $Z$;
the singleton bits $a,b$ then have the same names and decoders for every pin. Pinned factors become
nonnegative unary or constant terms. Thus the inputs apply to all the slices
used below, including completion-only compatible pairs.

\begin{lemma}[Global disagreement exchange]\label{lem:exchange}
Choose a full optimizer at each even boundary row of a response satisfying
\eqref{eq:global-gap}. Every component of the graph induced by the variables
on which two chosen optimizers disagree contains an even number of original
boundaries.
\end{lemma}
\begin{proof}
Exchange the two assignments on one such component. Every factor either
keeps its two evaluations or exchanges them: a crossing factor's outside
endpoint agrees in the assignments. The sum of full energies is unchanged.
If the component contained an odd number of originals, both new boundary
rows would be odd. Their response sum is strictly above twice a threshold
separating the parity banks, while the original two even values are below
it. This contradicts unchanged energy. Ties among hidden optimizers cause
no exception.
\end{proof}

An exact restriction that preserves one optimizer at every cheap row keeps
each even value and can only raise odd values. It therefore preserves the
strict global condition, though generally not a prescribed full table.
This explains why the resource minima range over all strict-gap responses.

\begin{lemma}[Two elementary reductions]\label{lem:reductions}
In a hidden-minimal presentation there is no nonempty hidden-only piece
attached through a compatible pair. In a scope-minimal presentation, after
hidden isolates are removed, every hidden degree is at least three, every
boundary degree at least two, and there is no such hidden-only piece.
\end{lemma}
\begin{proof}
Own all factors touching the interior of the piece, leaving interface-only
factors outside. Exact minimization gives one finite nonnegative rational
table on the compatible pair. Removing the interior preserves the entire
response and width, because the replacement lies in the fixed completion.
It strictly saves hidden variables. For scope minimality first eliminate
hidden vertices of degree one or two: the replacement has at most one pair,
so this saves a scope. A nonempty hidden-only interior then owns at least
three scopes incident with any of its vertices, and adds at most one pair.
It strictly saves scopes. An isolated hidden variable minimizes to a
nonnegative constant and is removed separately. More generally a hidden-only
component with empty attachment also minimizes to a nonnegative constant;
it belongs to an owned arm or side and is removed there.

A boundary of degree zero is additively separable and cannot prefer a bit
according to the parity of the other boundaries. At a boundary leaf, compare
any two chosen even optimizers having opposite leaf bits. Its hidden
neighbour must change by Lemma~\ref{lem:exchange}; Booleanity makes that
neighbour a fixed literal of the boundary across the whole even bank.
It cannot instead be another original, since two originals vary independently
on this bank for $n\ge3$. Restrict and contract that actual edge. All cheap
values survive and at least one genuine scope disappears. The resulting
graph is a minor, so width is preserved. This contradicts scope minimality.
\end{proof}

\subsection{Locating a boundary cherry}
A width-two graph on at least three vertices has a same-vertex 2-tree
completion: use a width-two elimination order, complete neighbour pairs,
and reinsert the vertices on edges, adding a starting triangle as needed.
Completion is structural, not the addition of costs.

Make a bipartite incidence graph with one node for every completion edge
and one for every triangle, joining a triangle to its three edges. It is a
tree: adding a new 2-tree vertex attaches one triangle node and two edge
nodes on an existing edge node. For each graph vertex, its occurrences
form a connected subtree. Deleting an edge node $pq$ therefore separates
vertex interiors meeting only on $p,q$; each incident part begins with a
triangle $pqz$. Deleting a triangle similarly gives its three edge sides.

Boundary occurrence subtrees are disjoint. Otherwise a compatible pair of
originals would occur, contrary to Proposition~\ref{prop:inputs}(2) after
pinning the others. Contract those subtrees, and trim unmarked leaves.
Every boundary mark is a leaf: a path between two other marks passing
through its occurrence subtree must cross a boundary-containing edge node.
(A triangle containing that boundary has only one edge not containing it.)
That edge would give the excluded boundary-supported separator.
No unmarked edge node can branch toward three marks, by the book exclusion.
All remaining branch nodes are all-hidden triangles. Suppressing degree-two
nodes gives a trivalent tree with the $n$ originals as leaves.

Such a tree has a \emph{cherry}, an internal node adjacent to two leaves.
For example, a branch next to an endpoint of a longest leaf-to-leaf path
must have its third branch terminate in a leaf, or the path could be extended.
Lifting this node to the completion gives an all-hidden triangle $u,v,w$:
the $uv$ side contains just original $a$, the $vw$ side just original $b$,
and the $uw$ side the other $n-2$ originals, denoted $Z$. Actual factors
have disjoint interiors and are owned once by these sides and the triangle.
The cherry uses $a$ on $uv$ and $b$ on $vw$. To translate these names
to the fixed Sun convention in \eqref{eq:sun-edges}, put
$(u_{\rm local},v_{\rm local},w_{\rm local})=(w_{\rm cherry},u_{\rm cherry},v_{\rm cherry})$.
Thus the ears keep their names and only the hidden triangle is cyclically
renamed. Sections~2--4 use the cherry convention; Section~5 and the appendix
use the fixed convention of \eqref{eq:sun-edges}.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.85,every node/.style={font=\small}]
\node[circle,draw](u)at(-.8,.5){$u$};\node[circle,draw](v)at(0,1.5){$v$};\node[circle,draw](w)at(.8,.5){$w$};
\node[circle,draw](a)at(-1.7,1.7){$a$};\node[circle,draw](b)at(1.7,1.7){$b$};\node[draw](z)at(0,-.7){$Z$ fragment};
\foreach \x/\y in {u/v,v/w,u/w,a/u,a/v,b/v,b/w}{\draw(\x)--(\y);}
\draw[dashed](z)--(u);\draw[dashed](z)--(w);
\end{tikzpicture}\qquad
\begin{tikzpicture}[scale=.85,every node/.style={font=\small}]
\node[circle,draw](t)at(0,1){$uvw$};
\node[draw](uv)at(-1,2){$uv$};\node[draw](vw)at(1,2){$vw$};\node[draw](uw)at(0,0){$uw$};
\node(a)at(-1.6,2.9){mark $a$};\node(b)at(1.6,2.9){mark $b$};\node(z)at(0,-.9){other marks $Z$};
\foreach \x/\y in {t/uv,t/vw,t/uw,uv/a,vw/b,uw/z}{\draw(\x)--(\y);}
\end{tikzpicture}
\caption{The lifted cherry and its edge--triangle incidence tree, schematically. Square nodes on the right are compatible pairs; the circle is a completion triangle. Its two marked leaf sides contain $a,b$. The dashed connections on the left indicate attachment of a whole fragment on $uw$, not extra primitive edges. Completion edges carry no added costs.}
\end{figure}

\subsection{Why the same claw works in every slice}\label{sec:synchronization}
\paragraph{Step 1: a decoder independent of the pin.}
The singleton bit $a$ is decoded by the chosen separator state $(u,v)$:
equal separator states could not support opposite $a$ bits. Exchanging
the entire singleton arm at that fixed separator would turn two cheap
even assignments into expensive odd assignments at unchanged total energy.
Pin all but one original in $Z$. Proposition~\ref{prop:inputs}(4), after
exact prescribed-pair compression of the arms, gives a claw of central
states. Its $uv$ projection has the center point twice and two singleton
points. The visible bit $a$ takes each value twice on a ternary even bank,
so the doubled point has one value and the two singleton points the other.
Consequently its decoder is $a=u\xor v\xor\alpha$.
Any two three-point subsets of a square overlap,
so global decodability forces the same $\alpha$ for all pins.

\paragraph{Step 2: one omitted corner.}
They also omit the same square corner. Otherwise their union uses all
four states with this XOR decoder. Let $A(a,u,v)$ be the exact arm response.
At every used pair, flipping $a$ while fixing the outside is globally
expensive, so $A(\text{wrong},u,v)>A(\text{correct},u,v)$.
Add the nonnegative separator table
$M-A(\text{correct},u,v)$, with $M$ its maximum correct value. This makes
every correct value $M$ and every wrong value larger. It would be a strict
ternary response with compatible original pair $u,v$, a contradiction.
If $\alpha=1$, complement $a$ first to give the even-cheap convention.

\paragraph{Step 3: one central claw and its normal form.}
The same reasoning on $vw$ fixes its omitted corner. The corner opposite
each omission is the projection of the claw's center. The two projected
centers determine $(u,v,w)$, and hence the whole claw.
After hidden complements and fixed visible gauges,
all chosen cheap optimizers therefore have
\begin{equation}\label{eq:synchronized}
 (u,v,w)\in\{000,100,010,001\},\qquad
 a=u\xor v,\quad b=v\xor w,\quad \pii(Z)=u\xor w.
\end{equation}
Visible gauges can be compensated in one $Z$ coordinate so that global
even parity remains the cheap bank. The central state is determined by
$(a,b)$, without uniqueness of internal arm optimizers being assumed.

\begin{lemma}[Bare singleton arms]\label{lem:bare}
The two singleton arms can have no internal hidden vertex in either a
hidden minimum or a scope minimum followed by a hidden minimum.
Moreover they are already bare in \emph{every} scope minimum.
\end{lemma}
\begin{proof}
An arm has only three used triples of its outer bit and two separator bits.
For $(a,u,v)$ these are $000,110,101$. The three interface columns,
up to complement, are the three singleton patterns on these inputs;
they and their complements exhaust the six nonconstant Boolean columns.
Choose a deterministic minimizing extension at each triple. Any Boolean
column on these three inputs is a constant or a literal of one of the
three interface variables: up to complement, its singleton is one of the
three inputs. Restrict all arm-hidden variables to these columns globally.
Cheap energies survive, other minima rise, and each original pair becomes
at most one interface pair. The interface triangle attached on the
compatible separator certifies width. Removing an arm-hidden variable
contradicts hidden minimality, or primary scope/secondary hidden minimality.

For the every-scope-optimum assertion let an arm have $t\ge1$ internal
hidden vertices and $m$ owned scopes touching a vertex outside its separator.
Every internal hidden degree is at least three and its original degree
at least two. Each separator endpoint has at least one arm incidence:
without it the arm's preference for its outer bit could not reverse
between the two used states differing only at that endpoint: at both,
$A(\mathrm{wrong})>A(\mathrm{correct})$ was proved above. Write $m_{\rm sep}$ for the number of incidences of owned edges with
the two separator vertices. Counting both ends of every owned edge gives
$2m=\sum_{z\notin\{u,v\}}\deg_{\rm arm}(z)+m_{\rm sep}$. Thus
$2m\ge3t+2+1+1\ge7$, giving $m\ge4$. The restriction replaces the arm
by at most three interface pairs, a strict scope saving. Hence even without
secondary minimization the arm must be bare.
\end{proof}

\section{The successor triangle and the resource recurrence}\label{sec:recurrence}
Assume $n\ge4$, and choose a hidden minimum or a scope minimum followed
by a hidden minimum. Such integer minima exist because the class is
nonempty; no compactness of the cost space is needed. Use the synchronized
bare cherry from Section~\ref{sec:interfaces}. The next-triangle lemma below applies to either displayed minimum using
the stated reductions. The full-port-degree lemma is used only for scope
optima. Neither scope argument requires a secondary hidden minimum. Hidden-only pieces are excluded by Lemma~\ref{lem:reductions};
bare arms in every scope optimum are supplied by Lemma~\ref{lem:bare}. Write $H(u,w,Z)$ for the
response of the remaining $uw$ fragment, assigning interface-only costs
once. It has $h-3$ internal hidden vertices.

For each of the port states $00,10,01$, fix either corresponding $(a,b)$ and
central state in \eqref{eq:synchronized}. Every $Z$ tuple of parity $u\xor w$
occurs at a cheap optimizer; every wrong-parity tuple extends to an expensive
global row. The common outside energy cancels, giving strict separation
within each of these three conditional responses.

Here is a useful way to obtain a single strict response after pinning a
port. Pin $w=0$, let $L_u$ be the maximum good value of $H(u,0,Z)$, and put
$L=\max(L_0,L_1)$. Adding the nonnegative unary $L-L_u$ makes every good
value at most $L$ and every wrong value strictly above $L$. We obtain a
strict $(n-1)$-boundary source on $(u,Z)$. Pinning $u=0$ gives the companion
source on $(w,Z)$. Both operations retain all constants.

\begin{lemma}[The next triangle]\label{lem:successor}
Behind the cherry there is exactly one completion page on $uw$. Its first
triangle is $uwx$ with $x$ hidden. After exchanging $u,w$ if needed, the
only neighbour of $u$ in $H-uw$ is $x$, and $ux$ is genuine.
\end{lemma}
\begin{proof}
If two inside pages contained originals, retain one original from each and
retain $a$ from the outside cherry page, pinning all others. These three
groups meet only on compatible pair $uw$. Compress each group separately
on that prescribed pair and apply the book exclusion in
Proposition~\ref{prop:inputs}(3). Hence only one inside page bears originals.
Every other inside page would be a nonempty hidden-only piece, forbidden
by Lemma~\ref{lem:reductions}. At least one inside page exists since $Z$
is nonempty. This proves uniqueness.

Its first third vertex $x$ cannot be original: in the strict $u=0$ slice,
$w,x$ would be a compatible boundary pair. Retain them and one more member
of $Z$ (available since $n\ge4$) to contradict the ternary exclusion.
Delete the triangle node $uwx$ in the completion incidence tree. Suppose
its outgoing $ux$ and $wx$ sides both contain originals $c,d$. In the strict
$u=0$ source, the compatible boundary-supported pair $\{w,x\}$ separates
$c,d$. Pinning the other originals gives the excluded ternary separator.
Thus one outgoing side, say $ux$, is boundary-free. It has no interior by
Lemma~\ref{lem:reductions}. The completion therefore allows $u$ only the
neighbours $w,x$ inside $H$. After pinning $w$, original $u$ cannot be
isolated in a strict response, so $ux$ is genuine.
\end{proof}

\begin{lemma}[The four-hidden saving]\label{lem:hidden-step}
$h_n\ge h_{n-1}+4$.
\end{lemma}
\begin{proof}
In a hidden minimum, the balanced $w=0$ source has $h_n-3$ hidden vertices
and boundary leaf $u$ with hidden neighbour $x$. Compare any chosen cheap
optimizers with opposite $u$ bits. Exchange forces $x$ to change. Since it
is Boolean, one fixed $\epsilon$ satisfies $x=u\xor\epsilon$ throughout
the cheap bank. Restrict to this relation and contract the actual edge
$ux$, keeping the boundary identity $u$. Cheap values survive, other values
can only rise, primitive cells stay nonnegative, and a graph minor preserves
width. This removes one more hidden vertex. Thus
$h_{n-1}\le h_n-4$.
\end{proof}

\begin{lemma}[Full residual port degrees]\label{lem:port-degree}
In a scope minimum the six pairs $au,av,bv,bw,uv,vw$ are genuine, and
both $u,w$ have degree at least two inside the full fragment $H$, including
$uw$ if present.
\end{lemma}
\begin{proof}
The original degrees force the four spokes. Here a root is the central hidden state in \eqref{eq:synchronized}.
Compare roots $100$ and $010$
with $Z$ tuples differing in one coordinate. The disagreement component
containing $b$ contains $v$, while $a,w$ agree. Without $uv$ it cannot
reach the one differing original in $Z$, so it contains only original $b$.
This forces $uv$. In the comparison $010$ versus $001$, start instead
at differing $a$; the analogous argument forces $vw$.

For the degree assertion, a port with no neighbour, or only the other port,
is excluded by roots $100$ versus $000$ and exchange. Suppose $u$ has just
one neighbour $p\ne w$ in $H$; in particular $uw$ is absent. The opposite
port slice makes $p$ hidden: an original neighbour would give a compatible
boundary pair. Compare any root-$100$ optimizer with any optimizer of root
$000,010,001$. If $p$ agreed, the component of $u$ would be blocked there
and contain exactly one original, respectively $a,b,a$. Thus $p$ changes
in every comparison. Booleanity forces $p=u\xor\epsilon$ over the entire
cheap bank. Contracting actual $up$ saves a scope while preserving strictness,
contrary to minimality. The argument for $w$ is identical.
\end{proof}

\begin{lemma}[The nine-scope saving]\label{lem:scope-step}
$e_n\ge e_{n-1}+9$.
\end{lemma}
\begin{proof}
Choose a primary scope minimum and then a hidden minimum. There are at most
$m_H=e_n-6$ scopes in $H$: $au,av,bv,bw,uv,vw$ are outside, while any
$uw$ table is owned inside $H$. Lemma~\ref{lem:successor} gives one port $u$
whose neighbours there are contained in $\{w,x\}$; the full-degree lemma
forces both $uw,ux$ to be genuine. Write $d_w=\deg_H(w)\ge2$.
Pinning $w$ removes its $d_w$ scopes; balancing adds only a unary. The
remaining boundary $u$ is a leaf. Its actual-copy contraction, as in
Lemma~\ref{lem:hidden-step}, removes at least one further scope. Other
pairs map to at most one pair each, so aggregation cannot increase the count.
The resulting strict $(n-1)$-boundary source has at most
$m_H-d_w-1\le e_n-9$ scopes. All pinned costs remain as unaries or constants.
\end{proof}

The ternary anchors are $h_3=3,e_3=9$. Induction proves the lower halves
of Theorem~\ref{thm:resources}. To attain them, put the explicit uniform
Sun with response $3+2\pii$ at each vertex of any trivalent tree with
$n$ leaves (the tables are given in the appendix). There are $k=n-2$
blocks and $k-1$ connectors, giving $3k+(k-1)=4n-9$ hidden vertices and
$9k=9n-18$ distinct scopes. Join local width-two decompositions at each
shared variable.

Let $d_v$ be the parity at block $v$. Every connector occurs twice, so
$\xor_v d_v=\pii(x)$. Conversely any defect pattern $d$ with that XOR
is achieved by unique connector values: peel a leaf block, solve for its
connector, and continue; the final equation follows from the total XOR.
The minimized energy is $3k+2\sum_v d_v$. An even row permits zero defects,
an odd row exactly one. This gives the stated exact benchmark on every tree.

\begin{corollary}[Resource counts for finite signed real costs]\label{cor:real-resources}
The resource minima and scope-equality graph in Theorem~\ref{thm:resources}
also hold when arbitrary finite signed real primitive cells are allowed,
and the response may vary over the strict parity-gap class.
\end{corollary}
\begin{proof}
Normalize separable pairs first, keeping the same genuine graph. There
are finitely many cells and assignments. The strict bank gap is positive,
and every genuine mixed difference is nonzero. Approximate the remaining
real cells by rationals closely enough to preserve both properties:
each complete energy changes by at most the sum of its cell errors, and
the minimum of finitely many such energies obeys the same uniform bound.
No genuine edge is lost and no new pair is introduced. Add a rational
constant to each primitive to make every cell nonnegative. This adds one
uniform constant to the response and changes neither graph nor gap.
The rational theorem now gives the lower bounds and equality graph for
the original graph as well. Rational upper witnesses are already real
witnesses. The operation does \emph{not} preserve a prescribed absolute
response, so it gives no signed-cost version of the later baseline bound.
\end{proof}

\begin{corollary}[A sharp deficient-budget example]\label{cor:error}
If a target has strict bank gap $\Delta$, any width-two response with fewer
than $4n-9$ hidden vertices or fewer than $9n-18$ genuine scopes has uniform
error at least $\Delta/2$. For the benchmark $3(n-2)+2\pii$ this bound is
attained by the constant $3(n-2)+1$, using no hidden variable or scope.
\end{corollary}
\begin{proof}
Error less than $\Delta/2$ preserves the strict global separation and
contradicts the resource lower bound. The displayed constant has error one.
For nonuniform banks only the lower bound, not universal attainment, is asserted.
\end{proof}

\section{Why every scope optimum is a Sun tree}\label{sec:equality}
We now fix \emph{any} scope optimum. There is no secondary hidden minimum.
Remove hidden isolates into their nonnegative minimum constants.
Lemma~\ref{lem:reductions} and the every-presentation part of
Lemma~\ref{lem:bare} apply without changing its graph. The next-triangle
and full-port-degree arguments use exactly these hypotheses and global
exchange; neither uses secondary hidden minimality.

For $n=3$, the incidence-tree argument has three singleton arms at one
hidden triangle. Apply the bare-arm proof cyclically to all three arms.
Thus only three hidden vertices
remain, and the ternary input forces the full Sun. This supplies the
equality base without assuming that a three-hidden theorem already
classified every nine-scope presentation.

Assume the graph assertion at $n-1$ and take $9(n-2)$ scopes at $n$.
Use its bare synchronized cherry. There are exactly six scopes outside
$H$, so $m_H=9(n-2)-6$. The successor and full-degree lemmas give
$N_H(u)=\{w,x\}$ and $\deg_H(w)\ge2$. Pin $w$ and copy-contract $ux$.
The output is strict at $n-1$; hence
\[
 9(n-3)\le m_H-\deg_H(w)-1,
\]
forcing $\deg_H(w)=2$. Write $N_H(w)=\{u,p\}$. The opposite-port
compatible-pair exclusion makes $p$ hidden, just as it did $x$.

Both symmetric operations now yield exactly $9(n-3)$ scopes:
pin $w$ and contract $ux$, or pin $u$ and contract $wp$.
There is no hidden cancellation in this count. Before contraction the
surviving boundary is a leaf, so contraction relabels its hidden neighbour
and deletes their edge; it merges no surviving pairs. Every other mixed
difference is unchanged up to sign. An internal hidden vertex not contracted
loses at most its adjacency to the pinned port. Its original degree was at
least three, so it remains nonisolated. The induction hypothesis therefore
applies to the same surviving hidden vertices: they have degree four and
the new boundary has degree two.

If $x\ne p$, the first operation makes $x$ a boundary of degree
$\deg_H(x)-1=2$, and leaves hidden $p$ with degree $\deg_H(p)-1=4$.
Thus their original degrees are three and five. The other operation
reverses these conclusions, an impossibility. Therefore $x=p$.

We have found exactly the nine edges
\[
 au,av,bv,bw,uv,vw,uw,ux,wx.
\]
They are a Sun on ears $a,b,x$ and private triangle $u,v,w$. Its only
intersection with the remaining graph is $x$: the bare arms and the two
degree-two port statements account for all other incidences. The remainder
on $(x,Z)$ has $9(n-3)$ scopes. The pin-and-contraction construction is a
strict response on precisely that graph, with explicit nonnegative unary
and constant additions. Induction makes it a Sun tree in which $x$ is an
unshared boundary ear. Attach the removed Sun at that ear. This adds one
leaf block, three private hidden vertices and one hidden shared ear.

This proves the graph conclusion for every scope optimum. It also proves
that no port is shared by three blocks: at each induction step the attached
port was an original boundary ear in exactly one old block. Distinct block
neighbours use distinct ears. All private and shared hidden degrees are
four and all original degrees two. The count is $3(n-2)+(n-3)=4n-9$.
The construction in Section~\ref{sec:recurrence} proves the converse.

The conclusion concerns genuine graphs, not their primitive weights.
In particular it does not say that every local response is uniform or
that every prescribed strict table is realizable on every equality graph.
That numerical question is next.

\section{The absolute budget of a single Sun}\label{sec:local}
For a ternary table $f$, let $g$ be the unique affine singleton function
agreeing with its four even values:
\[
 g(z)=\mu+\alpha_a(-1)^a+\alpha_b(-1)^b+\alpha_c(-1)^c,
 \qquad \mu=\tfrac14\sum_{z\in\E_3}f(z).
\]
The four singleton characters are an orthogonal basis on the even bank.
Define its odd residuals $w(o)=f(o)-g(o)$. We use the following quantity:
\begin{equation}\label{eq:phi}
 \phi(w)=\frac{\sum_{o\in\Oset_3}w(o)-\min_{o\in\Oset_3}w(o)}2.
\end{equation}

\begin{theorem}[Local nonnegative budget]\label{thm:local}
If a literal Sun with finite nonnegative cells has all $w(o)>0$, then
$\mu\ge\phi(w)$. Conversely every positive rational four-vector $w$
has a nonnegative rational Sun realization with flat even value $\phi(w)$
and odd values $\phi(w)+w(o)$. All nine scopes are genuine.
\end{theorem}
\begin{proof}[Lower bound by one energy identity]
Every face margin is a sum of two positive residuals. The published
literal-Sun optimizer theorem \cite[Theorem~2.1]{sun} therefore applies:
the even-row hidden optimizers are unique and form a naturally labelled
claw, also for real cells. Complement hidden bits and make an even visible
translation so that the center row is $000$ with hidden $000$, and
\begin{equation}\label{eq:local-bank}
 B(000)=000,\quad B(011)=100,\quad B(101)=010,\quad B(110)=001.
\end{equation}
Here we return to the fixed local edge names in \eqref{eq:sun-edges};
the explicit change from the cherry convention was given in Section~2.1.

Fix an even row $e$ and omit its odd complement $\bar e$. On the remaining
three odd rows choose hidden $000$ at each unit row; if $111$ is present,
choose hidden $B(e)$ there. Call these three states $C_e(o)$. Direct
pair-cell cancellation gives the \emph{same} identity for all four $e$:
\begin{align}\label{eq:local-identity}
 &\sum_{z\in\E_3} E(z,B(z))+E(e,B(e))
       -\sum_{o\ne\bar e}E(o,C_e(o))\\[-2pt]
 &\quad=2\kappa+\sum_{z\in\{a,b,c,u,v,w\}}[U_z(0)+U_z(1)]\notag\\
 &\qquad+\sum_{\text{six spokes }ij}[T_{ij}(0,0)+T_{ij}(1,1)]
       +\sum_{ij\in\{uv,uw,vw\}}[T_{ij}(0,1)+T_{ij}(1,0)]\ge0.\notag
\end{align}
This can be checked one edge at a time; for $e=000$, the odd witnesses are
simply $001,010,100$ with hidden $000$. For $e=011$, they are $001,010,111$,
with hidden $000,000,100$. The other two choices permute the unit rows.
The unary and constant coefficients are displayed to prevent an implicit
free baseline shift.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Edge & $00$ & $01$ & $10$ & $11$\\\midrule
$uv$ &0&1&1&0\\ $uw$ &0&1&1&0\\ $vw$ &0&1&1&0\\
$av$ &1&0&0&1\\ $aw$ &1&0&0&1\\ $bu$ &1&0&0&1\\
$bw$ &1&0&0&1\\ $cu$ &1&0&0&1\\ $cv$ &1&0&0&1\\\bottomrule
\end{tabular}
\end{center}
These are the cell coefficients in the five-even-energy sum minus the three trial energies for $e=011$; every unary cell has coefficient one and the constant has coefficient two. The other omitted-row identities give the same table. This cancellation uses the natural optimizer labelling in \eqref{eq:local-bank}, not merely an unlabelled claw, which is why that precise published theorem is imported.

Minimizing the three odd energies yields
$\sum_{o\ne\bar e} f(o)\le4\mu+f(e)$.
Because $g(\bar e)=2\mu-f(e)$ and $\sum_{o\in\Oset_3}g(o)=4\mu$, this is
$\sum_{o\ne\bar e}w(o)\le2\mu$. Omit a smallest residual to obtain
\eqref{eq:phi}. Every term on the right of \eqref{eq:local-identity} is
nonnegative; this is where absolute nonnegative primitive costs enter.
The argument is valid for finite real nonnegative cells as well.
\end{proof}

\begin{proof}[Attainment by four common-optimizer generators]
The appendix displays four nonnegative half-integral table collections:
$S_{001},S_{010},S_{100}$ with responses
$\tfrac12+\mathbf1_{z=o}$, and $U$ with response
$\tfrac32+\mathbf1_{z\in\Oset_3}$. They share a minimizing hidden state at
each of the eight rows. Thus nonnegative linear combinations add their
responses exactly, rather than just providing an upper bound on a minimum.

Let $m=\min w>0$. First suppose $w(111)=m$. Use
\begin{equation}\label{eq:generator-combination}
 mU+\sum_{o\in\{001,010,100\}}(w(o)-m)S_o.
\end{equation}
Its even value is $(\sum w-m)/2$, and its odd excesses are exactly $w$.
If a minimum occurs elsewhere, translate visible bits by the even vector
$o_{\min}\xor111$, construct, and undo the translation. The uniform
generator has nonzero mixed differences on every edge; the spikes have
the same signs or zero, as the displayed tables show. Since $m>0$ all nine
scopes remain genuine. Rational inputs give rational cells. A nonnegative
additional constant permits any larger rational baseline.
\end{proof}

Identity~\eqref{eq:local-identity} replaces the earlier local finite-cover
certificate in this paper's dependency chain. The four generators are
retained and explicitly credited in the supporting source history.
The proof imports the published claw theorem; it does not independently
reprove that theorem, nor assert a nonnegative budget bound for signed cells.

For a concrete allocation, take $w(001),w(010),w(100),w(111)=(2,3,4,1)$.
Then $\phi(w)=9/2$. The table sum
$U+S_{001}+2S_{010}+3S_{100}$ has every even value $9/2$ and odd values
$13/2,15/2,17/2,11/2$ in that order. The identity omitting odd $111$
forces $2+3+4\le2\mu$, so no nonnegative literal-Sun presentation can improve this
baseline. The same calculation explains both the allocation and its cost.

\section{A numerical criterion on a fixed tree}\label{sec:criterion}
Let $T$ be an unrooted trivalent tree with $n$ labelled leaves. Internal
vertices index Sun blocks; each internal edge is their shared Boolean port.
The three components of $T-v$ have nonempty leaf sets. Their parities form
a triple $P_v(x)$. Fix a complete positive rational table $H$ on the odd
boundary rows, fix a rational baseline $B$, and prescribe
\begin{equation}\label{eq:target}
 F(x)=B\quad(x\in\E_n),\qquad F(x)=B+H(x)\quad(x\in\Oset_n).
\end{equation}
Define four local caps at every internal vertex:
\begin{equation}\label{eq:caps}
 r_v(p)=\max\{H(x):x\in\Oset_n,\ P_v(x)=p\},\quad p\in\Oset_3,
 \qquad \Phi_T(H)=\sum_v\phi(r_v).
\end{equation}
Each fibre is nonempty and has $2^{n-3}$ rows.

For an internal edge cut $C\mid D$, and $\sigma\in\{0,1\}$, make the
matrix with rows the $C$ assignments of parity $\sigma$, columns the $D$
assignments of parity $1-\sigma$, and entries $H$. The \emph{cut test} is
\begin{equation}\label{eq:rectangle}
 \min(M_{ij},M_{i'j'})=\min(M_{ij'},M_{i'j})
 \quad\text{for all rows }i,i'\text{ and columns }j,j'.
\end{equation}
All two parity blocks at all internal edges must pass.

Here ``on the specified Sun tree'' allows pair tables only on its edges,
as well as unaries and a constant; individual edge tables may be zero or
separable in a competing presentation.

\begin{theorem}[Fixed-tree physical criterion]\label{thm:criterion}
The response \eqref{eq:target} has a nonnegative rational presentation on
the specified Sun tree if and only if its cut tests pass and $B\ge\Phi_T(H)$.
The least baseline is attained. At it every block can use the explicit
construction of Theorem~\ref{thm:local}; all its nine scopes are genuine.
Allowing zero or separable pair factors in competing presentations does
not lower this baseline.
\end{theorem}

\subsection{What the cut test means, before costs are introduced}
For any finite real matrix, \eqref{eq:rectangle} is equivalent to
\begin{equation}\label{eq:matrix-form}
 M_{ij}=\min\{\max_k M_{ik},\max_k M_{kj}\}.
\end{equation}
The right side is always at least $M_{ij}$. If both maxima were strictly
larger, a row witness $M_{ij'}$ and column witness $M_{i'j}$ would violate
\eqref{eq:rectangle}. Conversely a matrix $\min(A_i,B_j)$ passes every
rectangle test by taking the minimum of the same four numbers.

\begin{lemma}[Tree gluing]\label{lem:gluing}
For any finite real table $H$ on odd rows, the cut tests on $T$ are
equivalent to
\begin{equation}\label{eq:gluing}
 H(x)=\min_v r_v(P_v(x)).
\end{equation}
\end{lemma}
\begin{proof}
Fix a threshold $t$ and let $S_t=\{x:H(x)\ge t\}$. Formula
\eqref{eq:matrix-form} says that across a cut, two witnesses in $S_t$
with the same side parities may exchange their sides and stay in $S_t$.
If $r_v(P_v(x))\ge t$, there is a witness agreeing with $x$ on the three
component parities at $v$.

Suppose this holds at every internal vertex. Root $T$ at one of them.
Start with its witness. At each child vertex take a witness for that
vertex's desired three parities and graft its descendant side into the
current witness across the intervening edge. The parities match, so the
cut property keeps the result in $S_t$. At that child the leaf components
now have their desired bits; repeat recursively on its internal children.
The current witness keeps the desired parity on every component still to
be processed. Previously settled leaves outside the grafted subtree are unchanged.
After all internal edges have been traversed the witness equals $x$.
For $n=3$ there is no graft and the sole local parity triple is $x$ itself.
Taking $t=\min_v r_v(P_v(x))$ proves $H(x)\ge t$; the reverse inequality
follows from the definition of each maximum.

Conversely, for a fixed cut each local factor in \eqref{eq:gluing}
depends on only one side's assignment once the two side parities are fixed.
The result has form $\min(A_i,B_j)$ and passes \eqref{eq:rectangle}.
\end{proof}

\subsection{Why physical costs have this form}
Own each pair table in its unique block, assign connector unaries to one
incident block, and retain a single nonnegative global constant $\kappa$.
Minimize each block's three private hidden variables to obtain $f_v$.
All costs are retained exactly.

\begin{lemma}[Connector parity and affine cancellation]\label{lem:calibration}
In any presentation of \eqref{eq:target} on $T$, fixed complements of the
connectors make every even-row optimizer satisfy $q_e=\pii(x_C)$ across
cut $C\mid D$. Writing $g_v$ for the affine singleton interpolation of
$f_v$ on its even ports, one has
\begin{equation}\label{eq:calibration}
 \kappa+\sum_v g_v(z_v(x,q))=B\quad\text{for every }x,q,
 \qquad \kappa+\sum_v\mu_v=B.
\end{equation}
\end{lemma}
\begin{proof}
If even optimizers of opposite $C$ parities used the same connector state,
exchange the complete sides at that state. Both resulting rows are odd,
but the total energy remains $2B$, a contradiction. Both parity classes
occur. Their nonempty state sets are disjoint subsets of a two-element set,
so each is a singleton, differing by a fixed complement. On a tree all
these gauges can be imposed independently.

Every local even port triple occurs in a global even row. At the chosen
connectors private minimization must attain the local response. Hence on
the even bank $\kappa+\sum_v g_v=B$. Expand this equality in parity
characters of the leaf sets cut off by tree edges. More explicitly, on
arbitrary ports the sum has form
\[
 \kappa+\sum_v\mu_v+
 \sum_{\text{leaves }\ell}\beta_\ell(-1)^{x_\ell}
 +\sum_{e=vw\text{ internal}}(\alpha_{v,e}+\alpha_{w,e})(-1)^{q_e}.
\]
On the even bank replace each $q_e$ by its cut parity. Distinct tree-edge
splits are distinct up to complement: a trivalent tree has no degree-two
vertices. On the even bank two characters agree only for equal or
complementary leaf sets, and otherwise are orthogonal. Each leaf coefficient
must therefore vanish, and the two coefficients on each internal connector
must cancel. Substituting arbitrary $x,q$ now cancels these same singleton
terms identically, proving the first equality. Its constant term is the second.
\end{proof}

Let $w_v(p)=f_v(p)-g_v(p)$ on odd ports; its value on even ports is zero.
For any global odd $x$, solve the connector parity equations with precisely
one odd block, at any chosen $v$. The three ports there are $P_v(x)$.
Equation~\eqref{eq:calibration} gives candidate energy
$B+w_v(P_v(x))$, so $w_v(P_v(x))\ge H(x)$. In particular
\begin{equation}\label{eq:domination}
 w_v(p)\ge r_v(p)>0.
\end{equation}
There is no assumption of positive local residuals hidden in the calibration:
their positivity has just followed from the global strict response.

The set $S$ of odd blocks of an arbitrary connector assignment has parity
$\pii(x)$. It determines those connectors uniquely: across edge $e$,
\[
 q_e=\pii(x_C)\xor\bigoplus_{v\in S\cap C}1.
\]
Here $C$ denotes the whole tree component on one side, and $x_C$ its
leaf restriction. For an odd row, if $|S|>1$, take a terminal vertex $v$
of the smallest subtree spanning $S$. Such a vertex belongs to $S$;
otherwise it could be trimmed. All other defects lie along one of its branches,
and their number is even. Its ports thus coincide with $P_v(x)$, the
single-defect ports at $v$. Every other defect adds a positive residual.
Removing them and retaining only $v$ strictly lowers the energy. It follows
that
\begin{equation}\label{eq:physical-form}
 H(x)=\min_v w_v(P_v(x)).
\end{equation}
This proves cut compatibility. Theorem~\ref{thm:local}, monotonicity of
$\phi$ (it is half the sum of the three largest entries), and
\eqref{eq:calibration} give
$B=\kappa+\sum_v\mu_v\ge\sum_v\phi(w_v)\ge\Phi_T(H)$.

Conversely, pass the cuts and construct each local $r_v$ at baseline
$\phi(r_v)$. Their affine parts are constant. Even rows use zero defects,
odd rows use a single defect, by the same positive-residual argument.
The response is $\Phi_T(H)+\pii(x)\min_vr_v(P_v(x))$, with the last
term interpreted as zero on even rows. Lemma~\ref{lem:gluing} gives exactly
$H$ on odd rows. Add global constant $B-\Phi_T(H)\ge0$. This completes
the proof of Theorem~\ref{thm:criterion}.

\subsection{Useful consequences and the cost of compatibility}
For uniform $H=\Delta$, every tree passes and
$\Phi_T=\tfrac32(n-2)\Delta$. The benchmark in
Theorem~\ref{thm:resources} is the case $\Delta=2$.
More generally, if $H$ attains its minimum at $x$, the minimum in
\eqref{eq:gluing} forces some cap at $x$ to equal that minimum. Its whole
fibre, containing $2^{n-3}$ rows, must be at the minimum. Thus a unique
minimum is incompatible with every Sun tree when $n\ge4$. This is only a
necessary test. For example, at four boundaries put $H=2$ on $1000,0111$
and $H=1$ on the other six odd rows. All three tree cuts fail even though
the minimum occurs six times. Caps alone, without the cut tests, would
incorrectly suggest a realizable response.

\section{Choosing the best labelled tree}\label{sec:optimization}
The input here is the \emph{complete} positive rational odd table $H$.
Set $B_*(H)=\min_T\Phi_T(H)$ over cut-compatible labelled trivalent
trees, and $B_*=+\infty$ when none exists. This is optimization within
the Sun-tree class; it is not a minimum over arbitrary larger width-two graphs.

Choose one leaf as anchor $\ell_0$ and put $U=L\setminus\{\ell_0\}$.
Removing the anchor edge turns a trivalent tree into a rooted non-plane
binary tree on $U$. Conversely attach the anchor at a binary tree's root.
These operations are inverse. A descendant leaf set $S$ with children
$A,B$ contributes the local partition $(A,B,L\setminus S)$, and a proper
nonsingleton $S$ contributes exactly one internal cut. The root and
singleton splits are automatic. This explains the recurrence before any
set is encoded by a bit mask.

For any three-partition define $c(A,B,C)=\phi(r_{A,B,C})$ by
\eqref{eq:caps}. Let $g(S)$ mean that cut $S\mid L\setminus S$ passes;
it is automatic for a singleton and $S=U$. Define
\begin{equation}\label{eq:dp}
 D(\{\ell\})=0,\qquad
 D(S)=\begin{cases}
 +\infty,&g(S)\text{ fails},\\
 \displaystyle\min_{A\dot\cup B=S}
    [D(A)+D(B)+c(A,B,L\setminus S)],&g(S)\text{ passes}.
 \end{cases}
\end{equation}
Both children are nonempty. Each unordered partition is taken once, by
requiring a fixed distinguished leaf of $S$ to be in $A$.

\begin{theorem}[Topology optimization and full certificates]\label{thm:dp}
Equation~\eqref{eq:dp} gives $B_*(H)=D(U)$. Each finite optimum is attained
and a minimizing tree can be recovered. Product-sum recurrences count
all compatible trees and all optimal trees, including every tie. A certificate
listing every state and transition, checked against the original full input,
proves optimality or nonexistence within this class.
\end{theorem}
\begin{proof}
For a given descendant set, its local cost and incoming cut depend only
on its leaf sets, not on its internal topology or that of the outside.
Every admissible hierarchy has one root partition and two smaller
admissible hierarchies; conversely any such pair may be joined. Induction
on $|S|$ therefore proves \eqref{eq:dp}, with infinity exactly when no
hierarchy exists. The anchor bijection proves completeness at $U$.

Let $K(S)$ count compatible hierarchies and $Q(S)$ optimal ones. At a
singleton both are one; at a failed cut both are zero. Otherwise
\[
 K(S)=\sum_{A\dot\cup B=S}K(A)K(B),\qquad
 Q(S)=\sum_{(A,B)\text{ attaining }D(S)}Q(A)Q(B).
\]
An infinite state has no attaining partition. Different root partitions
are disjoint labelled possibilities; child choices are independent.
Retain every attaining partition for complete tie recovery, or choose
one recursively to recover a tree. The universal unfiltered count is
$(2n-5)!!$: add a specified new leaf by subdividing any edge of a smaller
tree, with deletion and suppression the unique inverse.

The certificate must include failed, infinite and nonminimal transitions,
not just one witness tree. The checker regenerates every unordered partition,
every cut test and every cap maximum from the full table, then verifies
the minima and counts in increasing set size. Completeness of the recurrence
is thus checked independently of which alternatives the producer selected.
\end{proof}

For a requested baseline $B$, feasibility is exactly $B_*<\infty$ and
$B\ge B_*$. The least nonnegative uniform lift is $\max(0,B_*-B)$ when
$B_*<\infty$, and infinite otherwise. The count $K(U)$ concerns compatibility
at \emph{some} baseline; it can be positive even when the requested $B$
is too small.

\subsection{Representatives for all local maxima}
A direct implementation scans every odd row for every local partition.
A smaller set of rows suffices. Express the anchor bit using odd parity,
leaving $m=n-1$ free bits $y$. Lift a row to its vector over $\Ftwo$
\[
 \nu(y)=(1,y_i,y_iy_j:1\le i<j\le m),\qquad
 d=1+m+\binom m2.
\]
Order rows by decreasing $H$, using a fixed order for ties, and retain a
row when its feature vector is independent of earlier retained vectors.

\begin{lemma}[All fibre maxima are retained]\label{lem:representatives}
The retained set has $d$ rows and contains a maximizing row of every
component-parity fibre of every three-partition.
\end{lemma}
\begin{proof}
The indicator of two prescribed component parities is, over $\Ftwo$, a
product of two affine parity forms. Reducing squares by $y_i^2=y_i$
shows that it is a linear functional of $\nu$;
the third parity follows from total odd parity. If the first row in a
fibre were dependent on earlier retained vectors, applying this functional
would show that at least one earlier row was also in the fibre, a contradiction.
The first row has maximal $H$. Finally the feature rank is $d$: evaluations
at $0$, the unit vectors, and their pairwise sums separate the constant,
linear and quadratic coefficients. Thus exactly $d$ rows are retained.
\end{proof}

The certificate checker deliberately recomputes caps from \emph{all} original
rows. It does not trust the representative set or its construction.

\subsection{Complexity and exactness conventions}
There are $2^{n-1}-1$ nonempty states and
$(3^{n-1}-2^n+1)/2$ unordered transitions. Testing every split by
\eqref{eq:matrix-form}, scanning its full parity matrices, costs $O(4^n)$
exact comparisons. Direct full-input cap scans give a simple $O(6^n)$
arithmetic bound. The representative implementation reduces the combined
bound to
\[
 O(4^n+n^2 3^n+n^4 2^n)
\]
exact arithmetic and elementary binary-vector operations: sort the input,
perform greedy elimination in $d=O(n^2)$ dimensions, cache representative
subset parities, and scan at most $d$ rows per transition. The full
certificate has $O(3^n)$ records, with $O(n)$-bit set labels. Counts need
$O(n\log n)$ bits since they are at most $(2n-5)!!$.

These bounds count rational comparisons and packed-mask operations; they
are not unit-cost bit bounds for arbitrary integers. Input denominators,
rational numerator lengths, mask operations and exact-count arithmetic add
their usual bit costs. One common denominator $D_0$ makes all state costs
integer multiples of $1/(2D_0)$. The explicit input already has $2^{n-1}$
entries. No polynomial guarantee for a succinctly represented $H$ is claimed.

\subsection{A worked family: when branching costs more}
Take six labelled leaves and rational parameters $0<l<h$. On odd assignments put
\begin{equation}\label{eq:worked}
 H(a,b,c,d,e,f)=l+(h-l)\mathbf1_{\{a=b,\ c=0\}},\qquad 0<l<h.
\end{equation}
Write $D=\{d,e,f\}$. A nontrivial internal cut (both sides of size at
least two) passes precisely when $a,b$ are on the same
side, or one side is $ac$ or $bc$. For the forward direction the high
condition factors into separate conditions on each parity block's two
sides. For necessity, a different cut separating $a,b$ has a member of
$D$ on each side. Toggle $a,b$ and one such member on each side of a high
row. The two rows remain high with the same side parities, while their
crossed rows have $a\ne b$ and are low, violating the cut test.

A compatible tree therefore contains split $ab\mid cdef$ or $abc\mid def$.
Indeed, without the $ab$ cherry, the path from $a$ to $b$ can contain only
one separating internal edge, the permitted $ac$ or $bc$ cherry edge;
the next vertex is incident to the other leaf, forcing the $abc$ split.
Conversely either special split makes every separating cut permitted.

On the high rows, a subset has constant parity exactly when it is a union
of $ab$, $c$, and $D$. At a block, the high rows thus reach one, two or
four odd port triples, giving respectively costs $l+h/2$, $l/2+h$, and
$3h/2$. If both special splits occur, the four blocks' high-cap counts
are $1,2,2,4$; with exactly one they are $2,2,2,4$; with neither they are
$2,4,4,4$. The endpoints of a special edge and the vertex incident to $c$
are distinct unless both special edges meet there, which explains these
three lists.

\begin{center}\small
\begin{tabular}{llrrl}\toprule
Special splits&Shape&Count&Compatible?&Cap sum\\\midrule
Both&Path&3&yes&$2l+4h$\\
Exactly one&Path&15&yes&$(3l+9h)/2$\\
Exactly one&Star&3&yes&$(3l+9h)/2$\\
Neither&Path&72&no&$(l+11h)/2$\\
Neither&Star&12&no&$(l+11h)/2$\\\bottomrule
\end{tabular}
\end{center}
For the counts, there are fifteen trees with the $ab$ cherry, nine with
the $abc$ split (three rooted choices on each side), and three with both.
There are fifteen stars, each a partition into three pairs; precisely
three include the $ab$ pair. All $105=7!!$ labelled trees are accounted for.
The $abc$ split forces a path when both special splits occur.

Thus $B_*=2l+4h$, attained on exactly three paths. The best star costs
$(h-l)/2$ more. At $l=1,h=5/2$, the optimal baseline is $12$, the best
star's $51/4$. The other $84$ trees are incompatible at every baseline;
their finite cap sums are not physical answers. At uniform $H=\Delta$,
in contrast, all $(2n-5)!!$ labelled trees tie at
$\tfrac32(n-2)\Delta$. These examples exercise both strict preferences
and ties in the optimization theorem.

\section{Scope, further extensions, and assurance}
\subsection{What has and has not been classified}
The resource theorem concerns all finite nonnegative rational width-two
presentations with a strict global parity gap. Its equality statement
classifies genuine graphs at the scope minimum, not all hidden minima
or all primitive weights. The fixed-tree theorem concerns flat even banks
with positive odd residuals. The global algorithm optimizes over precisely
those Sun trees, not arbitrary graphs with more resources. Dropping these
distinctions would produce stronger unsupported statements.

The resource counts and equality graphs extend to finite signed real
cells by the graph-preserving reduction in Corollary~\ref{cor:real-resources}.
The local nonnegative identity, affine calibration, cut gluing, and finite
topology statements are also valid for finite real parameters in their
stated domains. Rationality is retained for exact implementation and
rational synthesis. Nonnegativity is indispensable in the absolute-budget
bound: shifting signed costs does not preserve a prescribed baseline.

Natural next questions include numerical realization with nonflat even
banks, resource-constrained approximation outside the equality graphs,
and optimization under more general allowed interfaces. They are open
directions here, not consequences of the present criterion. The bounded
novelty search did not establish historical priority. In particular the
generic subset recurrence and greedy linear-independence argument are
standard methods; the claimed specialization is stated in Section~1.

\subsection{Reproducibility and evidence boundaries}
The accompanying support ZIP includes this exact manuscript and PDF,
explicit generator tables, an exact Python implementation, a separate
full-input topology-certificate checker, source bindings, proof and novelty
audits, claim records, and clean-replay receipts. The root README gives
quick and full standard-library routes. The small identity and generator
checks are transparent finite arithmetic; the arbitrary-$n$ arguments are
the written proofs, not a conclusion inferred from sampled graphs.
When applying a certificate to a separately supplied request, compare its
embedded complete input with that request; the independent checker does not
receive an external expected input automatically. Full-input certificates
establish the answer for their particular tables.
They are not proof-assistant formalizations of the universal theorems.

The structural proof imports the published ternary interfaces explicitly
listed in Proposition~\ref{prop:inputs}; the local identity imports the
published Sun optimizer theorem. Those companion results have written
proofs and AI review, with the assurance limits disclosed in their records.
The present paper does not turn those premises into externally certified
mathematical facts. Candidate status is retained for every principal claim.

\subsection{AI assistance and the human role}
Robert Barritz directed the investigation, chose its goals, read project
material as a non-specialist and retains responsibility for release and
correction decisions. No human mathematician has examined this work.
That non-specialist reading is not technical validation. OpenAI Codex/GPT
systems and Anthropic Claude systems contributed substantive mathematics,
code, drafting and adversarial review during the research program. The
edition-specific record distinguishes inherited reviews, current proof-aware
checks, statement attacks and a fresh package-only exposition audit. An AI
review is not human or formal verification, and model-family separation
alone does not establish reviewer independence.

Current diagnostic computations use exact rational and integer arithmetic
in Python 3.12 on a Windows workstation; LaTeX/MiKTeX and Poppler build and
render the article. The advertised routes require no numerical solver,
network service, paid API or GPU. The computational record names actual
versions, commands and completed scopes; small examples and full-input
certificates supplement the analytical proofs. Earlier discovery searches
and historical AI conversations are not required to read or replay this paper.

This candidate follows AIM-R v2.5 \cite{AIMR}. Human understandability is
a separate release requirement and cannot be replaced by successful code.
The support record supplies the release gates, claim statuses, actual human
assessment and limitations. Corrections can be submitted through
\url{https://tally.so/r/XxVr7O}. Original author-controlled text and software
are offered under CC0; linked third-party literature retains its own rights.
The paper and supporting record share DOI \href{https://doi.org/10.5281/zenodo.23565586}{10.5281/zenodo.23565586}.
The supporting archive is \texttt{RT\_PARITY\_SUN\_TREES\_20261022\_V3\_SUPPORT.zip}.

\clearpage\appendix\section{Four explicit local generators}\label{app:generators}
Each entry below is twice the pair table in cell order $00,01,10,11$;
``$0$'' means four zero cells. No unaries or constant are used.
\begin{center}\small
\begin{tabular}{c|cccc}\toprule
Pair&$S_{001}$&$S_{010}$&$S_{100}$&$U$\\\midrule
$uv$&$(1,0,0,1)$&$0$&$0$&$(3,0,0,1)$\\
$uw$&$0$&$(1,0,0,1)$&$0$&$(0,0,0,4)$\\
$vw$&$0$&$0$&$(1,0,0,1)$&$(0,0,0,4)$\\
$av$&$(0,2,0,0)$&$0$&$(0,1,1,0)$&$(0,4,0,0)$\\
$aw$&$0$&$(0,2,0,0)$&$(0,1,1,0)$&$(0,2,2,0)$\\
$bu$&$(0,2,0,0)$&$(0,1,1,0)$&$0$&$(0,4,0,0)$\\
$bw$&$0$&$(0,1,1,0)$&$(0,2,0,0)$&$(0,2,2,0)$\\
$cu$&$(0,1,1,0)$&$(0,2,0,0)$&$0$&$(0,3,1,0)$\\
$cv$&$(0,1,1,0)$&$0$&$(0,2,0,0)$&$(0,3,1,0)$\\\bottomrule
\end{tabular}
\end{center}
Their common minimizing hidden states, in visible order
$000,001,010,011,100,101,110,111$, are
\[
 000,000,000,100,000,010,001,011.
\]
For each column, subtract its stated response from all eight hidden-state
energies at each row. All resulting numbers are nonnegative and the listed
state has residual zero. This is a direct eight-by-eight verification per
generator, with the complete residual matrices in the machine-readable
identity receipt. It proves both minimality and the common-state property;
checking only the energy of one state would prove neither. Together with
nonnegative coefficients in \eqref{eq:generator-combination}, this supplies
all local upper witnesses without a solver.

For the uniform integer $3/5$ Sun used in the resource proof, take $2U$.
A width-two decomposition consists of the central bag $uvw$ and its three
adjacent bags $avw,buw,cuv$. Identifying equal ear variables in different
blocks joins these bag trees at a vertex; no bag grows. This also makes
the resource upper bounds independently inspectable from the tables.

\end{document}